\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,tikz,xcolor,float,fancyhdr}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{navy}{HTML}{142F49}
\definecolor{teal}{HTML}{00665F}
\definecolor{slate}{HTML}{4F6371}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Liheng Ji},pdftitle={The Star Number Characterizes Exact Distributed Agnostic Learning},
 pdfsubject={Computational learning theory and communication complexity},
 pdfkeywords={Distributed learning, agnostic learning, communication complexity, star number},
 pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1}
\floatstyle{ruled}
\newfloat{algorithm}{htbp}{loa}
\floatname{algorithm}{Algorithm}
\newcommand{\algline}[3]{\par\noindent\makebox[1.7em][r]{\scriptsize\color{slate}#1}\hspace{.9em}\hspace{#2em}#3\par}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\HH}{\mathcal H}
\newcommand{\X}{\mathcal X}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Risk}{\operatorname{err}}
\newcommand{\signs}{\{-1,+1\}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\starno}{\mathfrak{s}}

\newcommand{\Return}{\textbf{return} }
\title{\bfseries\color{navy}The Star Number Characterizes Exact Distributed Agnostic Learning}
\author{Liheng Ji}
\date{\small\color{slate}19 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Several sites hold parts of a labeled sample and must agree on a classifier that makes at most as many mistakes as the best hypothesis in a fixed binary class.
With a fixed number of sites and no promise on the optimal mistake count, we show that randomized learning with arbitrary binary output takes polylogarithmically many bits if and only if the class has finite star number.
For star number $s<\infty$, our protocol uses $O_s(k\log^5(2Nn))$ bits and $O(\log(2n))$ rounds for $k$ sites, $n$ examples and a public domain of size $N$.
The key case is thresholds, for which a random measurement gives both a candidate classifier and information about the scores of all cuts.
Each batch of measurements either matches the best cut or halves the score still needed to do so.
For every infinite class, deterministic learning, randomized proper learning and exact estimation of the optimal mistake count each require linear communication in the worst case.
\end{abstract}

\section{Introduction}
\label{sec:intro}

On an ordered set of points, a threshold predicts $+1$ up to a cut and $-1$ thereafter. Two sites each hold one label at every point, and their labels can disagree. How many bits must they exchange to predict as well as the best threshold on the pooled data?

The sites could find an optimal threshold. Alternatively, they could agree on any binary classifier that makes at most as many mistakes. The distinction matters even when the sites cannot afford a single extra mistake. We show that finding an optimal threshold requires linear communication, as does merely reporting its mistake count. The second task admits a randomized protocol using only polylogarithmically many bits.

\paragraph{The open problem.}
Which hypothesis classes permit the second kind of guarantee? In the distributed learning model of \citet{fmm}, the sites receive an arbitrary partition of a labeled sample $S$ and communicate through a center. Given a class $\HH$, their common output $g$ must satisfy
\begin{equation}
 E_S(g)\le \min_{h\in\HH} E_S(h) =: \OPT ,
 \label{eq:goal}
\end{equation}
where $E_S$ counts mistakes with multiplicity. The term \emph{exact} refers to the absence of additive or multiplicative slack in~\eqref{eq:goal}. An improper learner may do strictly better than $\OPT$.

\citet{fmm} gave a deterministic protocol for every class of finite VC dimension under the promise that $\OPT$ is at most polylogarithmic in the domain size. They also proved that singleton indicators, which predict positive at just one point, can require linear communication without this promise. They asked for a characterization of the classes for which the promise can be dropped, and whether these include any infinite class \citep[Section~6]{fmm}.

\paragraph{Our answer.}
For each fixed class, the answer is determined by its \emph{star number}, a parameter from active learning \citep{hanneke}. Informally, a star consists of a reference labeling and a set of points at which the class can change one label at a time while preserving all the others. Efficient randomized learning is possible exactly when stars have bounded size. Thresholds form an infinite class of star number two. Singletons admit arbitrarily large stars. Both classes have VC dimension one.

\begin{table}[!htb]
\caption{When does exact distributed learning admit polynomial dependence on the number of sites and polylogarithmic dependence on domain and sample size? Each criterion is necessary and sufficient for the fixed class $\HH$.}
\label{tab:tasks}
\centering
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabular*}{.78\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Task & Criterion \\
\midrule
Randomized, arbitrary output & Finite star number \\
Deterministic, arbitrary output & Finite class \\
Randomized, proper output & Finite class \\
Randomized, report $\OPT$ & Finite class \\
\bottomrule
\end{tabular*}
\end{table}

For any infinite class, deterministic learning, proper learning and computing $\OPT$ each cost linearly many bits in the worst case. Table~\ref{tab:tasks} summarizes the separation.

\subsection{Proof Overview}

\paragraph{From general classes to ordered points.}
A large star lets two sites encode set disjointness in their labels. In the opposite direction, a theorem of \citet{atminas}, applied to prediction matrices as in \citet{blondal}, partitions the problem into a bounded number of blocks. On each block the hypotheses are thresholds in a suitable order. For a fixed group of hypotheses, we may compete with them separately on disjoint subsets of the domain and combine the predictions. This reduces the entire upper bound to one question about a single order.

\paragraph{How can approximate information suffice?}
An additive approximation to the best cut can leave the learner one mistake short. Instead, consider two nearly optimal cuts enclosing an optimal one. Every cut between them agrees outside their interval of disagreement. Inside it, the two endpoint predictions cancel pointwise. If a correct prediction earns one point and a mistake costs one, the average score of the endpoints is therefore exactly the score already secured outside. The remaining interval can be long even when very little score is left to earn.

We use random signs to estimate every cut score. Each set of signs specifies a classifier whose score the sites know exactly. If this classifier scores high enough, the sites return it. Otherwise, the estimation error is small compared with the score of the best cut. Two cuts chosen from the estimates then reduce the remaining target by at least a factor of two. Integrality turns this geometric decrease into an exact guarantee.

\paragraph{Why the other tasks are hard.}
Every infinite class with finite star number has arbitrarily large ordered restrictions on which all prefixes occur and the only other possible positive sets are suffixes. On these restrictions, the optimal mistake count can encode set disjointness. A separate argument on pairs of inputs rules out deterministic protocols even when their output may be arbitrary.

\subsection{Related Work}

Distributed boosting makes communication-efficient learning possible for realizable samples of finite VC classes \citep{balcan,kane}. The resilient boosting algorithm of \citet{fmm} tolerates mistakes and exploits a bound on their optimal number. Our protocol exploits the structure of the class and works even when every hypothesis makes a constant fraction of mistakes.

\citet{kane} study an additive error guarantee in a model charging for both bits and transmitted examples. Their singleton lower bound is the starting point for the lower bound in \citet{fmm}. \citet[Problem~3.2]{kontonis} use the version with public example locations. A related manuscript \citep{additive} studies the dependence on additive accuracy for halfspaces and classes of bounded VC dimension. On $n$ examples, setting $\eps=1/(2n)$ forces~\eqref{eq:goal} by integrality. Even a bound of $\widetilde O(1/\eps)$ then gives only $\widetilde O(n)$, leaving the polylogarithmic question unresolved. Our proofs are independent of that manuscript.

The star number controls several worst-case quantities in active learning \citep{hanneke}. The connection between bounded stars and ordered blocks is already present in the sign-rank argument of \citet[Section~1.1.4]{blondal}. We use that structure to transfer a learning protocol across classes. Its random measurements draw on classical signed sketches and dyadic range queries \citep{ams,ccf,cm}. We use each signed measurement as the score of a feasible prediction rule.

\section{Model and Main Results}
\label{sec:results}

\paragraph{Inputs and communication.}
Fix a nonempty class $\HH\subseteq\signs^{\X}$. The class and a finite domain $U\subseteq\X$ of size $N\ge 1$ are public. An adversary splits $n\ge 1$ labeled examples in $U\times\signs$ among $k\ge 2$ sites. Each site sees only its own multiset $S_i$, and $S$ is their multiset union. A point may occur repeatedly with either label. For a rule $g$ we write
\[
 E_S(g)=\sum_{(x,y)\in S}\mathbf{1}\{g(x)\ne y\}.
\]
The sites exchange bits through a center with no input. We charge the worst-case total number of bits over inputs and coin tosses, including each copy of a broadcast. We use the usual bit protocol convention in which the transcript specifies the schedule and termination, so that timing conveys no information. Simultaneous messages between the sites and center in one direction take one round. Local computation is unrestricted.

\paragraph{Outputs.}
The sites and center must agree on a binary rule $g$ satisfying~\eqref{eq:goal}. For randomized protocols this joint event must have probability at least $2/3$ on every input. A deterministic protocol must succeed on every input. For \emph{proper} learning we also require $g\in\HH$. In the \emph{value} problem all parties must instead report $\OPT$ exactly. A rule on $U$ can be extended outside $U$ by a fixed sign. For proper output one can publicly fix a representative in $\HH$ of every restriction to $U$.

\paragraph{Quantifiers.}
As in \citet[Definition~2.1]{fmm}, protocols may depend on $U$. We call a task \emph{efficient} for $\HH$ if a polynomial in $k$, $\log(2N)$ and $\log(2n)$ bounds its bit cost uniformly over all such $U$ and samples. We fix $\HH$ before choosing the bound, as in the question about individual classes in \citet[Section~6]{fmm}. The original definition also lists the VC dimension as a parameter. For a fixed class it is constant whenever the star number is finite, since a shattered set witnesses a star of the same size. Section~\ref{sec:star} explains why a bound depending on the class only through its VC dimension is impossible. All logarithms are base two unless specified otherwise.

\begin{definition}[Star number \citep{hanneke}]
A star of size $m$ consists of distinct points $x_1,\ldots,x_m$ and hypotheses $h_0,h_1,\ldots,h_m\in\HH$ with
\[
 h_i(x_j)\ne h_0(x_j) \quad\Longleftrightarrow\quad i=j
 \qquad (1\le i,j\le m).
\]
The star number $\starno(\HH)$ is the supremum of the attainable sizes, possibly infinity.
\end{definition}

Only predictions on the displayed points matter. For the class of singleton indicators on an infinite domain, a singleton outside the set serves as its all-negative center. Every point can then be flipped separately. For thresholds on the line, only the two points adjacent to an interior cut can be flipped separately, and both flips are possible.

\begin{theorem}[Exact learning]\label{thm:main}
Randomized learning with arbitrary binary output is efficient for $\HH$ if and only if $s=\starno(\HH)<\infty$. In this case it suffices to communicate
\[
 O_s\!\left(k\log^5(2Nn)\right)\ \text{bits in }\
 O\!\left(\log(2n)\right)\ \text{rounds}.
\]
If $s=\infty$, for every $N$ there is a public $N$-point domain on which two sites need $\Omega(N)$ bits with $n=2N$.
\end{theorem}

\begin{theorem}[Other exact tasks]\label{thm:other}
Each of the following tasks is efficient for $\HH$ if and only if $\HH$ is finite.
\begin{enumerate}
\item Deterministic learning with arbitrary binary output.
\item Randomized proper learning.
\item Randomized computation of $\OPT$.
\end{enumerate}
For every infinite $\HH$ and every $N$ divisible by four, there is a common $N$-point domain on which each task requires $\Omega(N)$ bits for two sites with $n=2N$.
\end{theorem}

In all four lower bounds each site has one label at each point, so the sample locations and their ownership are public. Sending both label sequences gives a matching $O(N)$ upper bound on these instances. The lower bounds allow public coins for randomized tasks. Our upper bounds charge for distributing every random seed.

Appendix~\ref{app:det} gives the exact order of the deterministic cost for general even sample sizes. Appendix~\ref{app:population} gives the corresponding randomized classification for learning an equal mixture of two distributions with additive excess risk.

\section{From Stars to Thresholds}
\label{sec:reduction}

We first prove the lower bound of Theorem~\ref{thm:main}. We then show why a single protocol for thresholds suffices for the converse.

\subsection{A Star Encodes Set Disjointness}
\label{sec:star}

Suppose $\HH$ has a star of size $N$ with center $h_0$. Alice and Bob hold strings $a,b\in\{0,1\}^N$ and wish to decide whether some coordinate satisfies $a_i=b_i=1$. On the star domain, Alice labels $x_i$ by $(-1)^{a_i}h_0(x_i)$ and Bob uses $(-1)^{b_i}h_0(x_i)$. This is the singleton construction of \citet{kane} and \citet[Lemma~5.1]{fmm} with labels oriented relative to $h_0$.

If the strings are disjoint, $h_0$ makes the fewest possible mistakes at each point. Indeed, it agrees with both labels when both bits are zero, and every prediction makes one mistake when the bits differ. Thus even an improper rule cannot beat $h_0$. At a common one, the hypothesis $h_i$ corrects both mistakes at $x_i$ and changes no other prediction on $U$. On every successful run we therefore have
\[
 E_S(g)<E_S(h_0)
 \quad\Longleftrightarrow\quad
 \exists i \text{ with } a_i=b_i=1 .
\]
The same equivalence holds with $\OPT$ in place of $E_S(g)$.

One party can simulate the center, and exchanging local mistake counts costs $O(\log(2N))$ extra bits. By the randomized communication lower bound for disjointness \citep{raz}, every task in Theorems~\ref{thm:main} and~\ref{thm:other} costs $\Omega(N)$ bits on this domain. Infinite star number provides such a domain for every $N$.

This argument also explains the subscript $s$ in the upper bound. The finite class consisting of the negative constant and $m$ singleton indicators has VC dimension one and a star of size $m$. No bound polynomial in the VC dimension, $k$, $\log(2N)$ and $\log(2n)$ can hold with universal coefficients over all finite-star classes.

\subsection{The Structure of a Finite-Star Class}
\label{sec:matrix}

Let $\HH|_U$ be the set of distinct restrictions to $U$. On an ordered set $x_1,\ldots,x_M$, a threshold $h_t$ predicts $+1$ on the first $t$ points and $-1$ elsewhere, for $0\le t\le M$. We use the following consequence of the chain partition theorem of \citet[Theorem~2.1]{atminas}. The argument follows \citet[proof of Theorem~1.9 and Proposition~1.10]{blondal}.

\begin{lemma}[Ordered blocks]\label{lem:blocks}
If $\starno(\HH)=s<\infty$, there are partitions
\[
 U=X_1\sqcup\cdots\sqcup X_u,\qquad
 \HH|_U=H_1\sqcup\cdots\sqcup H_v
\]
with $u,v\le c_s$ for a constant depending only on $s$. For each pair $(i,j)$ there is an order on $X_i$ in which every member of $H_j$ restricts to a threshold on $X_i$.
\end{lemma}

\begin{proof}
Form the binary matrix with rows $x\in U$, columns $h\in\HH|_U$ and entries $\mathbf{1}\{h(x)=+1\}$. It contains neither an identity submatrix of order $s+2$ nor its complement, up to permutations. In either pattern, choose one column as center and discard its matched row. Each of the other columns flips just its own matched row among the remaining $s+1$ rows, a contradiction.

The bipartite graph of ones and its bipartite complement thus both exclude an induced matching of size $s+2$. Atminas's theorem gives partitions into boundedly many row and column groups such that each block has no induced matching of size two. Within one block the sets of columns containing a one in a given row must be nested under inclusion. Two incomparable sets would supply a column from each difference, giving the forbidden matching. Ordering the rows by decreasing inclusion makes the ones in each column a prefix.
\end{proof}

\subsection{Combining Local Predictions}
\label{sec:combine}

The order on $X_i$ can depend on $j$. Moreover, choosing the best cut independently on each $X_i$ may give cuts that no single $h\in H_j$ realizes. The freedom to output an arbitrary rule resolves both issues.

\begin{proposition}[Threshold protocol]\label{prop:threshold}
Consider a public order of $M\ge 1$ points. Let $N\ge M$ and $n\ge 1$ be public upper bounds on the domain and sample sizes. For $0<\alpha<1/2$, the parties can match or beat the best threshold with probability at least $1-\alpha$. The protocol uses $O_\alpha(k\log^5(2Nn))$ bits and $O(\log(2n))$ rounds.
\end{proposition}

We prove Proposition~\ref{prop:threshold} in Sections~\ref{sec:threshold} and~\ref{sec:measure}. We first use it to finish the reduction.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
All parties fix the partitions and orders from Lemma~\ref{lem:blocks} using only $\HH|_U$ and a public tie-breaking convention. The sites send their sample sizes using self-delimiting codes and the center announces $n$, at a total cost of $O(k\log(2n))$ bits. Let $S|_{X_i}$ denote all examples with locations in $X_i$.

In parallel for each $(i,j)$, apply Proposition~\ref{prop:threshold} on $X_i$ with the order for $H_j$, sample $S|_{X_i}$ and failure budget $\alpha=1/(3c_s^2)$. The global bound $n$ works even for an empty subsample. With probability at least $2/3$, the resulting rules $g_{ij}$ simultaneously satisfy
\[
 E_{S|_{X_i}}(g_{ij})\le E_{S|_{X_i}}(h)
 \qquad\text{for every } h\in H_j.
\]
Fix $j$ and define $g_j(x)=g_{ij}(x)$ for $x\in X_i$. Since the $X_i$ partition the domain, summing the inequalities gives $E_S(g_j)\le E_S(h)$ for every $h\in H_j$.

Finally, the sites report their mistake counts for each $g_j$ and the center announces a minimizing index. The group containing a global minimizer supplies a candidate meeting~\eqref{eq:goal}. Selection costs $O_s(k\log(2n))$ additional bits. There are at most $c_s^2$ parallel calls, giving the claimed bit and round bounds.
\end{proof}

\section{Exact Learning on One Order}
\label{sec:threshold}

Index the points by $1,\ldots,M$ and let $f_x$ be the sum of the labels at $x$. On an interval $I$, a rule $g$ scores
\[
 C_I(g)=\sum_{x\in I} f_x g(x).
\]
Each correct prediction contributes $+1$ and each mistake contributes $-1$. Maximizing the score is equivalent to minimizing the mistake count.

\subsection{What Remains to Be Earned?}

Maintain a range $[a,b]$ of cut indices containing a global maximizer, starting with $[0,M]$. The cuts in this range agree on every point outside $I=(a,b]$. We can commit to their common predictions there. All that remains is to earn
\begin{equation}
 V(a,b)=\max_{a\le t\le b} C_I(h_t)
 \label{eq:target}
\end{equation}
on $I$. This is a nonnegative integer, since $h_a$ and $h_b$ are opposites on $I$. The algorithm need not know its value.

Suppose we find a smaller range $[a',b']\subseteq[a,b]$ that still contains a maximizing cut. Write $I'=(a',b']$. On $I\setminus I'$ the new endpoints agree, and on $I'$ they are opposites. Averaging their predictions thus gives the common prediction on the part we can now fix and zero on the part that remains. By linearity,
\begin{equation}
 V(a',b')=V(a,b)-\frac{C_I(h_{a'})+C_I(h_{b'})}{2}.
 \label{eq:identity}
\end{equation}
If both endpoints are within $\Delta$ of the best score, the new target is at most $\Delta$, however many cuts remain between them (Figure~\ref{fig:score}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.16cm,y=.20cm,font=\small]
  \definecolor{cutink}{HTML}{153D66}
  \definecolor{cutgreen}{HTML}{00675A}
  \fill[cutgreen!8] (2,0) rectangle (6,15.2);
  \draw[gray!75] (0,15.8) -- (0,0) -- (8.3,0);
  \draw[gray!40] (0,6) -- (8,6);
  \draw[cutgreen,densely dashed] (0,12) -- (8,12);
  \foreach \y in {0,6,12,14}{\node[anchor=east] at (-.05,\y) {$\y$};}
  \foreach \x in {0,...,8}{\node[anchor=north] at (\x,-.15) {$\x$};}
  \draw[cutink,thick] (0,0) -- (1,6) -- (2,12) -- (3,10) -- (4,14)
      -- (5,10) -- (6,12) -- (7,6) -- (8,0);
  \foreach \x/\y in {0/0,1/6,3/10,4/14,5/10,7/6,8/0}
    \fill[cutink] (\x,\y) circle[radius=1.5pt];
  \foreach \x in {2,6}{
    \fill[cutgreen] (\x,12) circle[radius=2.4pt];
    \draw[cutgreen,densely dotted] (\x,0) -- (\x,12);}
  \node[anchor=south,text=cutgreen] at (2,12.4) {$a'$};
  \node[anchor=south,text=cutgreen] at (6,12.4) {$b'$};
  \node[anchor=south,text=cutink] at (4,14.4) {Best cut};
  \node[anchor=north] at (4,-2.2) {Cut index $t$};
  \node[rotate=90] at (-.87,7.6) {Score};
\end{tikzpicture}
\caption{The score left inside an interval. For pooled label sums $(3,3,-1,2,-2,1,-3,-3)$, the best cut scores $14$. Cuts $2$ and $6$ each score $12$. Their common predictions outside $(2,6]$ earn exactly $12$, leaving a target of $2$ inside. Cuts $3$ and $5$ are retained even though they score only $10$.}
\label{fig:score}
\end{figure}

This identity suggests how to use approximate scores. It suffices to find two nearly optimal endpoints enclosing an optimum, with an error small relative to $V(a,b)$. Yet cancellations in the labels can make $V(a,b)$ much smaller than the natural error scale of a random estimate. We address this case by using the random measurements themselves as candidate classifiers.

\subsection{From Estimates to an Exact Classifier}
\label{sec:iterate}

The next lemma states precisely what information we need in one iteration. Section~\ref{sec:measure} gives its construction.

\begin{lemma}[A rule and simultaneous score estimates]\label{lem:batch}
For any interval $I$ and $0<\zeta<1/2$, the parties obtain a binary rule $r$ on $I$, its exact score $R=C_I(r)\ge 0$, and estimates $\widehat C_t$ for all $0\le t\le M$. With probability at least $1-\zeta$,
\begin{equation}
 \max_{0\le t\le M}|\widehat C_t-C_I(h_t)|\le R/10 .
 \label{eq:relative}
\end{equation}
The parties use a constant number of rounds and communicate a total of
\[
 O\!\left(k\log^2(2N)\log(2N/\zeta)\log(2Nn)\right)
\]
bits, including the cost of distributing the random seeds.
\end{lemma}

The error bound in~\eqref{eq:relative} is in terms of a score that the protocol can actually attain. If the error allowance is large, the protocol already holds a high-scoring classifier. If the classifier is weak, the estimates are correspondingly accurate. Algorithm~\ref{alg:threshold} compares $R$ with an upper bound on the best cut score. If the comparison fails, it keeps the range spanned by all cuts whose estimates are within $2\eta$ of the largest estimate, where $\eta=R/10$. The factor two allows one error of size $\eta$ on each side of a comparison.

\begin{algorithm}[!htb]
\caption{Competing with the best threshold}
\label{alg:threshold}
\small
\setlength{\parskip}{1.5pt}
\algline{1}{0}{Set $[a,b]\gets[0,M]$ and $B\gets 2+\lceil\log n\rceil$.}
\algline{2}{0}{\textbf{for} $p=1,\ldots,B$ \textbf{do}}
\algline{3}{1.5}{\textbf{if} $a=b$ \textbf{then} \Return $h_a$.}
\algline{4}{1.5}{Set $I\gets(a,b]$.}
\algline{5}{1.5}{Obtain $r,R,(\widehat C_t)_t$ from Lemma~\ref{lem:batch} on $I$ with fresh coins and $\zeta=\alpha/B$.}
\algline{6}{1.5}{Set $\eta\gets R/10$ and $\widehat V\gets\max_{a\le t\le b}\widehat C_t$.}
\algline{7}{1.5}{\textbf{if} $R\ge\widehat V+\eta$ \textbf{then}}
\algline{8}{3}{\Return $r$ on $I$ and $h_a$ outside $I$.}
\algline{9}{1.5}{\textbf{end if}}
\algline{10}{1.5}{$T\gets\{t\in[a,b]:\widehat C_t\ge\widehat V-2\eta\}$.}
\algline{11}{1.5}{$[a,b]\gets[\min T,\max T]$.}
\algline{12}{0}{\textbf{end for}}
\algline{13}{0}{\Return $h_0$ if the iteration limit is reached.}
\end{algorithm}

\begin{proof}[Proof of Proposition~\ref{prop:threshold} given Lemma~\ref{lem:batch}]
Assume first that every call satisfies~\eqref{eq:relative}. In a given iteration put $V=V(a,b)$ and $\eta=R/10$. Then $|\widehat V-V|\le\eta$. If the algorithm returns $r$ on $I$, its score there is at least $V$, which suffices by the invariant outside $I$.

Otherwise, every maximizing cut in the range has estimate at least $V-\eta\ge\widehat V-2\eta$. Thus the new range still contains a global maximizer. Both selected endpoints have true score at least $\widehat V-3\eta\ge V-4\eta$. Equation~\eqref{eq:identity} implies that the new target $V'$ satisfies $V'\le 4\eta$. The failed return test gives
\[
 10\eta=R<\widehat V+\eta\le V+2\eta .
\]
Consequently $V'\le 4\eta<V/2$. Only the two extreme cuts in $T$ need to be nearly optimal. The range between them can include cuts outside $T$, as in Figure~\ref{fig:score}.

Initially $V\le n$. After at most $1+\lceil\log n\rceil$ strict halvings, a nonnegative integer target must be zero. At zero the return test succeeds since $\widehat V+\eta\le 2\eta\le R$. A singleton range also ends the protocol with an optimal cut. Thus the fallback output is never used on the event under consideration.

Conditionally on any history reaching a call, the interval is fixed and the new coins are independent of the history. The probability of any failed estimate is at most $B\zeta=\alpha$. The cap applies to every transcript, including failures. Multiplying the bound of Lemma~\ref{lem:batch} by $B$ gives
\[
 O\!\left(k B\log^2(2N)\log(2NB/\alpha)\log(2Nn)\right)
\]
bits in $O(B)$ rounds. This proves the proposition.
\end{proof}

\section{Estimating Cuts with Candidate Classifiers}
\label{sec:measure}

We prove Lemma~\ref{lem:batch}. The difficulty is to estimate many scores using a few messages, while tying the error to the performance of a classifier the parties can reproduce. To see the basic idea, split the interval into two blocks with label sums $d_1,d_2$. For two independent random signs, the parties can evaluate
\[
 Z=\sigma_1 d_1+\sigma_2 d_2
\]
by adding their local scores. The rule that predicts $\sigma_i$ throughout block $i$ has score $Z$. Reversing its signs if necessary gives score $|Z|$. At the same time, $\sigma_1Z=d_1+\sigma_1\sigma_2d_2$ is an unbiased estimate of $d_1$. Thus the number sent to evaluate one candidate also helps estimate the performance of other candidates.

\subsection{One Trial at All Scales}

Set $f_x=0$ outside $I$ and pad the ordered sequence with zeros to length $2^{\lceil\log M\rceil}$. Repeated bisection gives $L=1+\lceil\log M\rceil$ levels, from the whole sequence to singletons. For level $\ell$ write $d_{\ell i}$ for the sum of $f_x$ over its $i$th block, and let $d_\ell$ be the vector of block sums. Define the deterministic scale
\[
 K=\max_{\ell}\|d_\ell\|_2 .
\]
Only the analysis uses $K$. The parties also compute the exact total $w=\sum_x f_x$ once per call.

For each level independently, draw unbiased four-wise independent signs $(\sigma_{\ell i})_i$. One trial computes the $L$ integers
\begin{equation}
 Z_\ell=\sum_i\sigma_{\ell i}d_{\ell i}.
 \label{eq:measurement}
\end{equation}
Each integer is the score on $I$ of a rule constant on the blocks of that level. Across all levels and all trials, keep the rule with largest absolute score and reverse its predictions if needed. Its exact score is $R=\max |Z_\ell|$, where the maximum also ranges over trials. Ties are settled by a public order.

\paragraph{A lower bound on the attained score.}
Assume $K>0$ and fix a level with $\|d_\ell\|_2=K$. Expanding the moments using four-wise independence gives
\[
 \E Z_\ell^2=K^2,\qquad
 \E Z_\ell^4=3K^4-2\sum_i d_{\ell i}^4\le 3K^4.
\]
Indeed, only monomials with even multiplicities survive. If $p=\Pr(|Z_\ell|\ge K/2)$, splitting the second moment at $K/2$ and applying Cauchy--Schwarz yields
\[
 K^2\le K^2/4+\sqrt{p\,\E Z_\ell^4}.
\]
It follows that $p\ge 3/16$. Each independent trial thus has a constant probability of producing a rule of score at least $K/2$ after orienting the signs.

\paragraph{Estimating the score of every cut.}
At level $\ell$, the estimate of block $i$ is
\[
 \sigma_{\ell i}Z_\ell
   =d_{\ell i}+\sum_{j\ne i}\sigma_{\ell i}\sigma_{\ell j}d_{\ell j}.
\]
The last sum has mean zero and variance $\sum_{j\ne i}d_{\ell j}^2\le K^2$, since the cross terms have zero expectation.

Every prefix $[1,t]$ is a disjoint union $P_t$ of dyadic blocks with at most one block at each level. For example, the first seven points use blocks of lengths four, two and one. This decomposition follows by taking the powers of two in the binary expansion of $t$ from largest to smallest. Since a cut scores twice its prefix sum minus $w$, use the estimate
\begin{equation}
 Y_t=2\sum_{(\ell,i)\in P_t}\sigma_{\ell i}Z_\ell-w .
 \label{eq:estimate}
\end{equation}
The terms in this sum come from independent levels, so
\[
 \E Y_t=C_I(h_t),\qquad \Var(Y_t)\le 4LK^2 .
\]
All $M+1$ estimates use the same $L$ measurements. No independence across cuts is needed.

\subsection{Simultaneous Accuracy}

Average $12{,}800L$ independent trials per group. For any fixed cut, Chebyshev's inequality bounds the probability of error greater than $K/20$ in a group average by
\[
 \frac{4LK^2}{12{,}800L\, (K/20)^2}=\frac18.
\]
Use an odd number $q$ of independent groups and take the median $\widehat C_t$ of the group averages separately for each cut. An inaccurate median requires at least half of the groups to fail for that cut. Hoeffding's inequality \citep{hoeffding} bounds this probability by $\exp(-9q/32)$.

For the score guarantee we can count just the first trial in each group, giving $\Pr(R<K/2)\le(13/16)^q$. A union bound over this event and the $M+1$ cut estimates bounds the overall failure probability by
\[
 (13/16)^q+(M+1)\exp(-9q/32).
\]
Choose $q=O(\log(2N/\zeta))$ large enough to make the right-hand side at most $\zeta$. On the joint success event, $K/20\le R/10$, proving~\eqref{eq:relative}. Both events were compared with the fixed scale $K$, so selecting the best measured rule introduces no conditioning in the estimation argument. If $K=0$, the singleton level shows that all $f_x$ vanish, and the construction is exact.

\subsection{Bit Cost and Common Output}

For each level and trial the center draws four independent uniform coefficients of a polynomial of degree at most three over $\mathbb F_{2^L}$. Evaluations at any four or fewer distinct public block indices are independent and uniform by polynomial interpolation. Applying a fixed nonzero $\mathbb F_2$-linear functional to each evaluation gives the required sign bits. A seed therefore takes $4L$ bits.

The center sends all seeds in parallel. Each site returns one signed integer in $[-n,n]$ for each measurement and one for its contribution to $w$. The center sends the totals to every site. These three rounds let all parties reconstruct the scores, estimates, selected rule and subsequent interval from the same data. In particular, there is no need to transmit a table of $M$ predictions.

The $O(L^2q)$ measurements each require $O(k\log(2Nn))$ bits, including the seed and all copies of the total. This proves Lemma~\ref{lem:batch} and completes the proof of Theorem~\ref{thm:main}.

\section{When Is a Finite Class Necessary?}
\label{sec:lower}

We now prove Theorem~\ref{thm:other}. For a finite class, each site sends the mistake count of every hypothesis. The center returns a minimizing index and the minimum, so $O(k|\HH|\log(2n))$ bits suffice for all tasks. For infinite star number, Section~\ref{sec:star} already gives the three lower bounds. The remaining case is an infinite class with finite star number.

\subsection{A Common Ordered Restriction}

The matrix partition used for the upper bound also supplies the hard instances. For the lower bounds it matters which other hypotheses occur alongside a family of thresholds. An extra hypothesis could improve on every threshold and destroy a reduction based on the optimum.

\begin{lemma}[Prefixes and suffixes]\label{lem:ordered}
If $\HH$ is infinite and $\starno(\HH)<\infty$, then for every $N$ some ordered $N$-point domain has both of the following properties.
\begin{enumerate}
\item Every prefix, including the empty and full prefixes, is the positive set of a hypothesis on that domain.
\item Every hypothesis has a prefix or a suffix as its positive set on the domain.
\end{enumerate}
\end{lemma}

\begin{proof}
There are arbitrarily many points with pairwise distinct evaluation rows $(h(x))_{h\in\HH}$. Otherwise, finitely many representative points would distinguish all hypotheses, making $\HH$ finite.

Apply Lemma~\ref{lem:blocks} to a sufficiently large finite set of such points. The largest row group can be made arbitrarily large since $u\le c_s$. Give its rows any initial order. For a row $x$, write $A_j(x)=\{h\in H_j:h(x)=+1\}$. For each pair $x<y$, color the pair by the vector of relations between $A_j(x)$ and $A_j(y)$ over all $j$. Each relation is strict inclusion in one direction or equality, by nesting within a block. There are at most $3^{c_s}$ colors and the all-equal vector never occurs, since the rows are distinct.

By the finite Ramsey theorem \citep{ramsey}, we may take $N+2$ rows with a common pair color. In every column group the supports are monotone along these rows. Thus each column gives a prefix or a suffix. At least one group has strict inclusion throughout. Reverse the row order if necessary so that its supports strictly decrease. A column in the difference of two successive supports realizes the cut between those two rows. Deleting the first and last rows leaves all prefixes on the remaining $N$ points, including the two constant labelings.
\end{proof}

\subsection{Reporting the Optimum and Proper Learning}

Take $N=4m$ points from Lemma~\ref{lem:ordered}. The sites receive $m$-bit strings $a,b$. For block $j$ of four successive points, set $u_j=2a_j-1$ and $v_j=2b_j-1$. Alice and Bob assign the respective sequences of labels
\[
 (+1,u_j,-u_j,-1),\qquad (+1,v_j,-v_j,-1).
\]
Start from the all-negative prediction. Changing a point to positive saves exactly the sum of its labels in mistakes. Hence the saving of a prefix equals its pooled label sum. Each block has total zero, and the cumulative sums from the start of a block are
\[
 0,\quad 2,\quad 2+u_j+v_j,\quad 2,\quad 0 .
\]
The middle sum equals $4$ at a common one, $2$ at a disagreement and $0$ at a common zero. All prefix sums are nonnegative, so every suffix has nonpositive sum. By Lemma~\ref{lem:ordered}, the best saving over the entire class is exactly the largest prefix sum. There are $N$ positive labels among the $2N$ examples, giving
\[
 \OPT=
 \begin{cases}
 N-2 & \text{if the strings are disjoint},\\
 N-4 & \text{otherwise}.
 \end{cases}
\]
Reporting $\OPT$ therefore requires $\Omega(m)=\Omega(N)$ bits \citep{raz}. A successful proper learner attains precisely $\OPT$, which the sites can compute from its predictions with $O(\log(2N))$ additional bits. This proves both randomized lower bounds.

The same test would fail for an arbitrary output. For example, predicting $+1$ only at the first point of every block saves $2m$ mistakes on every input, enough to meet the target for $m\ge 2$ without learning whether the strings intersect.

\subsection{Deterministic Learning with Arbitrary Output}
\label{sec:cross}

Use the same domain. Consider the $2^N$ inputs $(a,-a)$, one for each $a\in\signs^N$, where the two vectors specify the sites' labels. A deterministic protocol of worst-case cost less than $N$ bits has fewer than $2^N$ leaves. Two different inputs $(a,-a)$ and $(b,-b)$ must reach the same leaf.

Both crossed inputs $(a,-b)$ and $(b,-a)$ follow that same transcript. At each step the speaking site sees its input from one of the original runs and the same message history. The center has no input and hence returns the same rule $g$ on both crosses.

Let $L(h)=\ip{a-b}{h}$, identifying rules with their prediction vectors. The two crossed samples give scores $L(h)$ and $-L(h)$. To match the best hypothesis on both, $g$ would have to satisfy
\[
 \max_{h\in\HH}L(h)\le L(g)\le\min_{h\in\HH}L(h).
\]
This would make $L$ constant on $\HH$. But if $a_i\ne b_i$, the prefixes of lengths $i-1$ and $i$ both occur, and their scores differ by $2(a_i-b_i)\ne 0$. This contradiction completes the proof of Theorem~\ref{thm:other}.

\section{Discussion}
\label{sec:discussion}

Two near-optimal cuts can agree on enough predictions to halve the remaining target. This allows the sites to compete with the best cut without determining its mistake count.

Two quantitative questions remain. First, how many bits are necessary for randomized improper learning of thresholds? Our protocol pays for several dyadic scales, simultaneous estimates and successive reductions of the target. We do not know which of these logarithmic factors are necessary. Second, what dependence on the star number is possible? The star construction forces linear cost on a star of size $s$, whereas the upper bound inherits a potentially large constant from the partition theorem. A direct protocol avoiding the full partition could narrow this gap.

We assume a public finite domain and place no computational bound on constructing the orders or evaluating the output. The sample model also matters. Our common hard instance has two labels per location. If each location occurs only once, singletons become easy even for proper learning, although the lower bound for proper threshold learning persists. Appendix~\ref{app:distinct} details this distinction.

\section*{Impact Statement}
This work studies the communication needed for distributed classification. The protocols exchange aggregate scores that can reveal information about individual labels, especially on sparse intervals. The communication bounds give no privacy guarantee. Applications involving sensitive data would require a separate privacy analysis.

\section*{AI Disclosure Statement}
OpenAI's ChatGPT contributed to identifying the research question, developing the protocols and lower bounds, deriving proofs, searching the literature, drafting the text, and preparing the figure and pseudocode. AI-assisted checks included rederiving the score and probability bounds, examining the reductions on boundary cases, and comparing the model and structural lemmas with the cited sources. The protocol and its analysis do not require access to a generative model.

\phantomsection

\appendix

\section{Deterministic Communication for General Sample Sizes}
\label{app:det}

The linear lower bound in Theorem~\ref{thm:other} uses a sample size proportional to the domain size. With no restriction on their ratio, the natural quantity is the number of possible histograms.

\begin{proposition}\label{prop:hist}
Fix an infinite binary class $\HH$, two sites, a domain size $N\ge 2$ and a public total sample size $n=2m\ge 2$. The worst-case deterministic communication complexity over all public $N$-point domains and samples of size $n$ is
\[
 \Theta\!\left(\log\binom{N+m}{m}\right)
\]
bits, both for arbitrary binary output and for proper output.
\end{proposition}

\begin{proof}
For the upper bound, each site encodes a histogram for each of the two labels. A histogram of total mass at most $m$ on $N$ coordinates has $\binom{N+m}{m}$ possibilities, by introducing a slack coordinate. A histogram of mass at most $2m$ can be represented by two such histograms. To see this, write it as a sorted list of points and split the list after the first $m$ entries, taking the second part to be empty if necessary. The center sends the received descriptions to both sites, so all parties can select the same proper minimizer using a fixed public tie-breaking rule. The constant number of messages and integer rounding preserve the claimed order.

For the lower bound, choose a star domain of size $N$ if $\starno(\HH)=\infty$, and the domain of Lemma~\ref{lem:ordered} otherwise. In either case, at each coordinate $i$ there are two hypotheses differing only at $i$ on the chosen domain. For a star, take the center and its $i$th neighbor. In the ordered case, take consecutive prefixes.

For each nonnegative integer vector $a$ of mass exactly $m$, consider the input on which Alice has histogram $a$ with all labels positive and Bob has the same histogram with all labels negative. If two different vectors $a,b$ give identical transcripts, the two crossed inputs also give that transcript by the argument in Section~\ref{sec:cross}. Their scores are $\ip{a-b}{h}$ and $-\ip{a-b}{h}$. A common output meeting both targets would force $\ip{a-b}{h}$ to be constant over $h\in\HH$. At a coordinate where the histograms differ, the chosen pair of hypotheses contradicts this conclusion.

There must therefore be at least $\binom{N-1+m}{m}$ distinct leaves. To compare logarithms, split the $N$ coordinates into two parts of size at most $N-1$. A histogram of mass at most $m$ is determined by its restrictions to these parts, each of mass at most $m$. Consequently
\[
 \binom{N+m}{m}\le \binom{N-1+m}{m}^{\,2}.
\]
Taking logarithms proves the lower bound.
\end{proof}

\section{The Role of Repeated Locations}
\label{app:distinct}

Suppose each point may occur at most once across the entire sample. The class of singleton indicators on an infinite domain can now be learned properly and deterministically with $O(k\log(2N))$ bits. Each site reports one positive point if it has any. The center selects one reported point and broadcasts its index. Predicting positive only there saves one mistake over the all-negative rule, the greatest possible saving for a singleton. If no site reports a positive, the parties use a publicly fixed singleton outside $U$.

In contrast, consider an infinite class of finite star number and the ordered domain of Lemma~\ref{lem:ordered} with $N=8m$. The randomized lower bounds for proper learning and for computing $\OPT$ still hold with a single example at each point. For the $j$th pair of input bits in Section~\ref{sec:lower}, give successive points in a block the labels
\[
 (+1,+1,u_j,v_j,-v_j,-u_j,-1,-1).
\]
Alice holds positions $1,3,6,8$ and Bob holds the rest, so each knows the labels it must supply. Every block has sum zero, and the prefix sums within it are
\[
 0,\quad 1,\quad 2,\quad 2+u_j,\quad 2+u_j+v_j,\quad 2+u_j,\quad 2,\quad 1,\quad 0 .
\]
These sums are nonnegative and reach four precisely at a common one. A suffix cannot save any mistakes. The optimum thus determines disjointness, and a proper output reveals the optimum after exchanging local mistake counts. Both tasks require $\Omega(N)$ bits even with distinct locations.

\section{Learning an Equal Mixture of Two Distributions}
\label{app:population}

Suppose site $i$ has independent sample access to a distribution $P_i$ on $U\times\signs$. The target is $P=(P_1+P_2)/2$. Samples are independent across sites and local sampling is free. Write $\Risk_P(g)=\Pr_{(x,y)\sim P}(g(x)\ne y)$ and $L^*=\min_{h\in\HH}\Risk_P(h)$. A minimizer exists since the public domain is finite.

\begin{proposition}\label{prop:risk}
Fix a nonempty binary class $\HH$ and require success with probability at least $2/3$ over sampling and protocol randomness. The bit bound must hold with a single polynomial in $\log(2N/\eps)$ for all $0<\eps\le 1/4$, public domains and pairs of distributions. Then the following criteria hold.
\begin{enumerate}
 \item A binary rule $g$ with $\Risk_P(g)\le L^*+\eps$ can be learned using $\operatorname{polylog}(2N/\eps)$ bits if and only if $\starno(\HH)<\infty$.
 \item For proper output, or for reporting a number within $\eps$ of $L^*$, the corresponding criterion is finiteness of $\HH$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Upper bound for arbitrary output.}
Suppose $\starno(\HH)=s<\infty$. Draw $\ell$ samples per site and run the protocol of Theorem~\ref{thm:main} with failure probability $1/6$. This requires only changing the failure budgets of the parallel calls. It uses at most $b=O_s(\log^5(4N\ell))$ bits. Let $\widehat L$ be the error fraction on the $2\ell$ samples and fix a population minimizer $h^*$.

Since the output may lie outside the class, uniform convergence over $\HH$ alone would not justify this step. Instead, fix the center's random tape independently of the samples. The center has no input, so each possible transcript determines one output. There are at most $2^{b+1}$ binary transcripts of length at most $b$. The set of all possible outputs for this tape is thus a fixed finite family, even though the output ultimately chosen depends on the sample.

For each fixed rule $g$, the $2\ell$ mistake indicators are independent, with average expectation $\Risk_P(g)$. Hoeffding's inequality and a union bound over all possible outputs and $h^*$ bound the probability of any deviation greater than $\eps/2$ by
\[
 2(2^{b+1}+1)\exp(-\ell\eps^2).
\]
Take $\ell=\lceil C_s\eps^{-2}\log^5(2N/\eps)\rceil$. A sufficiently large constant $C_s$ makes this probability at most $1/6$, since the dependence of $b$ on $C_s$ is only logarithmic to the fifth power. The bound holds for every fixed tape and thus after averaging over the tape. The empirical protocol separately fails with probability at most $1/6$ for every sample. With probability at least $2/3$, both guarantees hold and the output obeys
\[
 \Risk_P(g)\le\widehat L(g)+\eps/2
 \le\widehat L(h^*)+\eps/2
 \le L^*+\eps .
\]
The communication bound is $O_s(\log^5(2N/\eps))$ bits.

\emph{Finite classes.}
For finite $\HH$, each site takes $O(\eps^{-2}\log(2|\HH|))$ samples and sends the local mistake count of every hypothesis. With probability at least $2/3$, all pooled error fractions are within $\eps/2$ of their means. The empirical minimizer and the minimum fraction then solve the proper and value tasks, respectively, with $O_{\HH}(\log(2/\eps))$ bits.

\emph{Lower bounds.}
Use the lists from Section~\ref{sec:star} when the star number is infinite. For an infinite class with finite star number, use the four-point blocks of Section~\ref{sec:lower} for the proper and value tasks. In both constructions each list has $N$ examples. Let $P_i$ be uniform on the occurrences of the $i$th list. Each site can draw as many local samples as needed without communication, and $\Risk_P(g)=E_S(g)/(2N)$ on the original pooled lists.

Set $\eps=1/(8N)$. A successful learner must satisfy $E_S(g)\le\OPT+1/4$ and hence $E_S(g)\le\OPT$ by integrality. To run the disjointness test, the sites exchange the mistake counts on the original lists. For estimation, multiplying the reported value by $2N$ and rounding recovers $\OPT$ on every successful run. The corresponding disjointness lower bounds are $\Omega(N)$ bits, contradicting any polynomial bound in $\log(2N/\eps)$ along this sequence.
\end{proof}

\end{document}